\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\PP}{\mathbb{P}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sqf}{sf}
\DeclareMathOperator{\ord}{ord}

\allowdisplaybreaks[1]

\title{On Fixed-Diameter Quasi-Progressions of Integer Squares}
\author{\textbf{Chea Luke Berg}\\ \textit{Independent Researcher}}
\date{Original preprint: 9 December 2026; revised presentation: 18 December 2026;
priority revision: 19 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For every fixed nonnegative diameter $C$, we prove a bound depending only on $C$ for the
length of a quasi-progression of integer squares. Exact quadratic and cumulative-error
reconstruction gives a bounded-step lattice graph. Collinearity and two applications of
Faltings' theorem reduce its normalized states to a finite set, from which a contradiction
follows. This answers the first question of Brown, Erd\H{o}s and Freedman recorded as
Erd\H{o}s Problem 782.
\end{abstract}

\section{Statement and Scope}

The question considered here is the first question on squares in Brown, Erd\H{o}s and
Freedman~\cite{BEF1990}, recorded as Erd\H{o}s Problem 782~\cite{Bloom782}. Brown, Freedman
and Shiue subsequently stated the negative assertion as a conjecture in
\cite[Section 3]{BFS2003}. The diameter is fixed; the least gap, the initial square and the
length may all vary.

\paragraph{Prior work and independent proof.}
On 20 November 2026, Kenta Kitamura posted a Lean formalization of the negative answer to the
first question of Erd\H{o}s Problem 782 in the Formal Conjectures
repository~\cite{Kitamura2026}. This predates the original preprint of the present
independently developed proof, dated 9 December 2026. Both arguments use six collinear points
and genus-two arithmetic finiteness. The present exposition develops the argument through
explicit quadratic and cumulative-error reconstruction, signed clock states, two applications
of Faltings' theorem, and combinatorial and arithmetic closures. Its purpose is to provide a
detailed written proof, not to claim priority for the negative answer or the shared genus-two
strategy. The earlier formalization was brought to the author's attention after the original
preprint.

\begin{definition}[Square and quasi-progression]\label{def:qp}
A nonnegative integer $a$ is a square if there exists $x\in\Z_{\ge 0}$ such that $a=x^2$. For
an integer $C\ge 0$, a strictly increasing sequence
\[
b_0<b_1<\cdots<b_{\ell-1},\qquad \ell\ge 1,
\]
is a quasi-progression of diameter at most $C$ if an integer $d\ge 1$ satisfies
\begin{equation}\label{eq:gap}
d\le b_{i+1}-b_i\le d+C\qquad(0\le i<\ell-1).
\end{equation}
\end{definition}

When $\ell=1$ there are no inequalities in \eqref{eq:gap}; every one-term square sequence is
admitted. For $\ell\ge 2$ the least gap is a positive integer by strict increase. To see that
the terminology agrees with a bound on the difference of the largest and smallest gaps, write
\begin{align*}
d_{\min}&=\min_{0\le i<\ell-1}(b_{i+1}-b_i),\\
d_{\max}&=\max_{0\le i<\ell-1}(b_{i+1}-b_i).
\end{align*}
If \eqref{eq:gap} holds, then
\begin{align*}
d_{\min}&\ge d,\\
d_{\max}&\le d+C,\\
d_{\max}-d_{\min}&\le (d+C)-d=C.
\end{align*}
Conversely, if $d_{\max}-d_{\min}\le C$, take $d=d_{\min}$; then every gap is at least $d$ and
at most $d+C$. The two definitions are equivalent. If the original diameter is a real number
$C\ge 0$, the difference $d_{\max}-d_{\min}$ is an integer, so the bound $\lfloor C\rfloor$
suffices. We shall use integer diameters.

\begin{theorem}[Uniform bound on length]\label{thm:main}
For every $C\in\Z_{\ge 0}$ there is $K(C)\in\Z_{\ge 1}$ such that, for all $d\in\Z_{\ge 1}$ and
every strictly increasing sequence of nonnegative integer roots
\[
0\le x_0<x_1<\cdots<x_{\ell-1},
\]
if
\begin{equation}\label{eq:sqgap}
d\le x_{i+1}^2-x_i^2\le d+C\qquad(0\le i<\ell-1),
\end{equation}
then $\ell\le K(C)$.
\end{theorem}

The use of nonnegative roots is exact: if $b_i=u_i^2$ for an arbitrary integer $u_i$, set
$x_i=|u_i|$. Then $x_i^2=u_i^2=b_i$. As $x_i,x_{i+1}\ge 0$, the identity
\begin{align*}
b_{i+1}-b_i&=x_{i+1}^2-x_i^2\\
&=(x_{i+1}-x_i)(x_{i+1}+x_i)>0
\end{align*}
forces $x_{i+1}>x_i$. Indeed, $x_{i+1}+x_i$ is nonnegative and cannot equal zero when the
product is positive. Conversely $x_{i+1}>x_i\ge 0$ implies a positive difference of squares by
the same identity. Thus no sequence of squares is removed by passing to nonnegative roots.

\begin{definition}[Logical form of the assertion]\label{def:logical}
Write $\mathcal{P}(C,d,\ell,\mathbf{x})$ for the ordering and gap hypotheses of
Theorem~\ref{thm:main}, with $\mathbf{x}=(x_0,\ldots,x_{\ell-1})\in\Z_{\ge 0}^{\ell}$. The full
assertion is
\begin{equation}\label{eq:assertion}
\begin{gathered}
\forall C\in\Z_{\ge 0}\ \exists K\in\Z_{\ge 1}\ \forall d\in\Z_{\ge 1}\
\forall \ell\in\Z_{\ge 1}\ \forall\mathbf{x}\in\Z_{\ge 0}^{\ell}:\\
\mathcal{P}(C,d,\ell,\mathbf{x})\Longrightarrow \ell\le K.
\end{gathered}
\end{equation}
\end{definition}

The logical negation is obtained by reversing the quantifiers and negating the implication.
For fixed admissible $C,d,\ell,\mathbf{x},K$,
\begin{align*}
\neg(\mathcal{P}\Longrightarrow \ell\le K)
&\iff \mathcal{P}\text{ holds and }\neg(\ell\le K)\\
&\iff \mathcal{P}\text{ holds and }\ell>K.
\end{align*}
Consequently the negation of \eqref{eq:assertion} is precisely
\begin{equation}\label{eq:negation}
\begin{gathered}
\exists C\in\Z_{\ge 0}\ \forall M\in\Z_{\ge 1}\ \exists d\in\Z_{\ge 1}\
\exists \ell\in\Z_{\ge 1}\ \exists\mathbf{x}\in\Z_{\ge 0}^{\ell}:\\
\mathcal{P}(C,d,\ell,\mathbf{x})\text{ holds and }\ell>M.
\end{gathered}
\end{equation}
The contradiction argument will assume \eqref{eq:negation} and keep the corresponding $C$
fixed. Neither the initial square nor $d$ is fixed in this assumption. The case $C=0$ is the
classical obstruction to four distinct integer squares in arithmetic
progression~\cite{BFS2003,Conrad}. The following proof treats general $C$. It addresses only
the first question in~\cite{Bloom782}; the separate question about Hilbert cubes is not
included.

\section{Arithmetic Identities and Quadratic Reconstruction}

\begin{lemma}[Alternating quadratic wall]\label{lem:wall}
For $j\ge 0$ set $w_j=j^2+j+1$. Define $W_0=0$, $W_1=1$ and, for $j\ge 2$,
\begin{equation}\label{eq:wallrec}
W_j=w_{j-1}+w_{j-2}-W_{j-2}.
\end{equation}
Then $W_j=j^2$ for every $j\ge 0$.
\end{lemma}

\begin{proof}
For the two initial values, direct evaluation gives
\begin{align*}
W_0&=0=0^2 &&\text{by definition},\\
W_1&=1=1^2 &&\text{by definition}.
\end{align*}
Fix $j\ge 2$ and suppose that $W_k=k^2$ has already been established for all integers
$0\le k<j$. Because $0\le j-2<j$, in particular
\begin{equation}\label{eq:wallhyp}
W_{j-2}=(j-2)^2.
\end{equation}
Expand the two positional terms independently:
\begin{align*}
w_{j-1}&=(j-1)^2+(j-1)+1 &&\text{by definition}\\
&=j^2-2j+1+j-1+1 &&\text{by expansion}\\
&=j^2-j+1,\\
w_{j-2}&=(j-2)^2+(j-2)+1 &&\text{by definition}\\
&=j^2-4j+4+j-2+1 &&\text{by expansion}\\
&=j^2-3j+3.
\end{align*}
Their sum is therefore
\begin{align*}
w_{j-1}+w_{j-2}&=(j^2-j+1)+(j^2-3j+3)\\
&=2j^2-4j+4\\
&=j^2+(j^2-4j+4)\\
&=j^2+(j-2)^2.
\end{align*}
Substitute this identity and \eqref{eq:wallhyp} into the defining recurrence:
\begin{align*}
W_j&=w_{j-1}+w_{j-2}-W_{j-2} &&\text{by \eqref{eq:wallrec}}\\
&=j^2+(j-2)^2-W_{j-2} &&\text{by the preceding sum}\\
&=j^2+(j-2)^2-(j-2)^2 &&\text{by \eqref{eq:wallhyp}}\\
&=j^2.
\end{align*}
The strong induction is complete. In particular the even indices start at $W_0$, and the odd
indices at $W_1$; neither parity is omitted.

For later use, if $v\in\Z$, then $|v|\in\Z_{\ge 0}$. Applying the proved identity to the
absolute value gives
\begin{equation}\label{eq:wallabs}
W_{|v|}=|v|^2=v^2.
\end{equation}
The sign is retained separately when needed; the squared value alone does not determine it.
\end{proof}

\begin{proposition}[Complementary position vectors and inverse]\label{prop:vectors}
Suppose \eqref{eq:sqgap} holds. For $0\le i<\ell-1$ define
\begin{equation}\label{eq:error}
e_i=W_{x_{i+1}}-W_{x_i}-d\in\{0,1,\ldots,C\}.
\end{equation}
Then the vectors $L_i,Q_i$ defined below satisfy $L_iQ_i=d+e_i$, with inverse positions
\eqref{eq:inverse}. Their consecutive products differ by an integer in $[-C,C]$.
\end{proposition}

\begin{proof}
From \eqref{eq:sqgap} and Lemma~\ref{lem:wall}, subtraction of $d$ gives
\begin{gather*}
\begin{aligned}
d&\le W_{x_{i+1}}-W_{x_i}\le d+C,\\
0&\le W_{x_{i+1}}-W_{x_i}-d\le C,\\
0&\le e_i\le C.
\end{aligned}
\end{gather*}
All three terms defining $e_i$ are integers; thus $e_i\in\{0,1,\ldots,C\}$. Introduce the
complementary positions
\begin{equation}\label{eq:LQ}
L_i=x_{i+1}-x_i,\qquad Q_i=x_{i+1}+x_i.
\end{equation}
By Lemma~\ref{lem:wall}, the forward and reflected products are
\begin{align*}
L_iQ_i&=(x_{i+1}-x_i)(x_{i+1}+x_i)\\
&=W_{x_{i+1}}-W_{x_i}=d+e_i=Q_iL_i.
\end{align*}
The inverse reconstruction retains the individual positions:
\begin{equation}\label{eq:inverse}
x_i=\frac{Q_i-L_i}{2},\qquad x_{i+1}=\frac{Q_i+L_i}{2}.
\end{equation}
The integrality and ordering conditions follow by direct subtraction and addition:
\begin{align*}
Q_i-L_i&=(x_{i+1}+x_i)-(x_{i+1}-x_i)=2x_i\ge 0,\\
Q_i+L_i&=(x_{i+1}+x_i)+(x_{i+1}-x_i)=2x_{i+1},\\
L_i&=x_{i+1}-x_i\ge 1.
\end{align*}
It follows that $Q_i\equiv L_i\pmod 2$ and $Q_i\ge L_i\ge 1$. Conversely, these conditions on
$Q_i,L_i$ ensure that the two values in \eqref{eq:inverse} are nonnegative integers in
strictly increasing order. If the next position is defined, then
\begin{align*}
Q_i+L_i&=2x_{i+1},\\
Q_{i+1}-L_{i+1}&=(x_{i+2}+x_{i+1})-(x_{i+2}-x_{i+1})\\
&=2x_{i+1},\\
Q_{i+1}-Q_i&=L_i+L_{i+1}.
\end{align*}
The change between two adjacent products is consequently
\begin{align*}
e_{i+1}-e_i&=(L_{i+1}Q_{i+1}-d)-(L_iQ_i-d)\\
&=L_{i+1}(Q_i+L_i+L_{i+1})-L_iQ_i\\
&=(L_{i+1}-L_i)Q_i+L_{i+1}(L_i+L_{i+1}).
\end{align*}
Since $0\le e_i,e_{i+1}\le C$, this change belongs to $[-C,C]$. This calculation does not force
either contribution to vanish. The reflected product is equal to the original product by
commutativity, not by a change of the admissible coordinate domain.
\end{proof}

\begin{proposition}[Cumulative reconstruction]\label{prop:cumulative}
For the original sequence, the cumulative errors $E_i$ satisfy \eqref{eq:recon} below.
Conversely, any increasing integer-square sequence satisfying \eqref{eq:recon} with $d\ge 1$
satisfies the original gap inequalities.
\end{proposition}

\begin{proof}
Set $A=W_{x_0}$, $E_0=0$ and
\begin{equation}\label{eq:cumerr}
E_i=\sum_{j=0}^{i-1}(L_jQ_j-d)=\sum_{j=0}^{i-1}e_j\qquad(i\ge 1).
\end{equation}
Telescoping gives
\begin{align*}
W_{x_i}-A&=\sum_{j=0}^{i-1}(W_{x_{j+1}}-W_{x_j})\\
&=\sum_{j=0}^{i-1}(d+e_j)=id+E_i.
\end{align*}
Thus the full quadratic reconstruction is
\begin{equation}\label{eq:recon}
x_i^2=A+id+E_i,\qquad 0\le E_{i+1}-E_i\le C.
\end{equation}
For any indices $0\le u<v<\ell$, subtraction of the two reconstructed equations yields
\begin{align*}
x_v^2-x_u^2&=(v-u)d+E_v-E_u,\\
E_v-E_u&=\sum_{j=u}^{v-1}e_j,\\
0&\le E_v-E_u\le C(v-u).
\end{align*}
In particular $0\le E_i\le Ci$. Conversely, if integer squares satisfy \eqref{eq:recon} and
the increment bounds, then
\begin{align*}
x_{i+1}^2-x_i^2&=(A+(i+1)d+E_{i+1})-(A+id+E_i)\\
&=d+(E_{i+1}-E_i)\in[d,d+C].
\end{align*}
Thus the cumulative formulation is equivalent to the original inequalities, not a relaxation.
\end{proof}

\section{Finite Words and the Common Cumulative Reconstruction}

\begin{lemma}[Unbounded realizations of one error word]\label{lem:word}
Fix $C\ge 0$. If sequences satisfying \eqref{eq:sqgap} have unbounded length, then there exist
an infinite sequence of integers $E_0,E_1,\ldots$ with $E_0=0$ and $0\le E_{i+1}-E_i\le C$, and
finite square sequences of lengths $\ell_n\ge n+2$ with parameters $A_n\in\Z_{\ge 0}$ and
$d_n\in\Z_{\ge 1}$, such that
\begin{equation}\label{eq:prefix}
x_{n,i}^2=A_n+id_n+E_i\qquad(0\le i\le n).
\end{equation}
Moreover $d_n\to+\infty$.
\end{lemma}

\begin{proof}
For a finite word $v=(v_0,\ldots,v_{j-1})\in\{0,\ldots,C\}^j$, let $\mathcal{L}(v)$ be the set
of lengths $\ell\ge j+1$ of actual square sequences satisfying \eqref{eq:sqgap} and $e_i=v_i$
for $0\le i<j$. Call $v$ extendible if $\mathcal{L}(v)$ is unbounded in $\Z$. For the empty
word $v=\varnothing$ there is no condition on the errors. In terms of these length sets, the
hypothesis says
\[
\forall M\ge 1\quad \exists \ell\in\mathcal{L}(\varnothing):\ \ell>M.
\]
The empty word is extendible by assumption. Suppose an extendible word of length $j$ has been
chosen. Each sequence extending it with at least $j+1$ errors has one of $C+1$ values for its
next error. For $a\in\{0,\ldots,C\}$ write $(v,a)$ for the word obtained by appending $a$ to
$v$. Every length in $\mathcal{L}(v)$ either is $j+1$ or is in at least one of the sets
$\mathcal{L}(v,a)$. Consequently,
\[
\mathcal{L}(v)\subseteq\{j+1\}\cup\bigcup_{a=0}^{C}\mathcal{L}(v,a).
\]
If every such extension had bounded realizable length, choose $B_a\ge 0$ with $\ell\le B_a$ for
every $\ell\in\mathcal{L}(v,a)$ (including the empty-set case). Then
\[
\ell\le\max\{j+1,B_0,\ldots,B_C\}\qquad(\ell\in\mathcal{L}(v)),
\]
contradicting the unboundedness of $\mathcal{L}(v)$. Hence at least one extension is
extendible.

For an explicit recursive choice, start with $v^{(0)}=\varnothing$. Having chosen $v^{(j)}$,
define
\begin{align*}
\mathcal{A}_j&=\{a\in\{0,\ldots,C\}:(v^{(j)},a)\text{ is extendible}\},\\
e_j&=\min\mathcal{A}_j,\\
v^{(j+1)}&=(v^{(j)},e_j).
\end{align*}
The set $\mathcal{A}_j$ is a nonempty finite set of integers by the preceding argument, so its
minimum exists. By definition $v^{(j+1)}$ is extendible. Induction yields an infinite word
$(e_i)_{i\ge 0}$ for which
\[
v^{(j)}=(e_0,e_1,\ldots,e_{j-1})
\]
is extendible for every $j\ge 1$. At this stage the word is fixed once and for all. In
particular, the assertion is not that there is one infinite increasing sequence of squares
having a single fixed gap parameter. The prefix realizations may be different finite
sequences. Define $E_i$ by \eqref{eq:cumerr}. For each $n\ge 1$ select a realizing sequence of
length $\ell_n\ge n+2$ whose first $n$ errors equal $e_0,\ldots,e_{n-1}$, and write
$A_n=x_{n,0}^2$. Denote the errors of this particular realizing sequence by $e_{n,j}$. For
$0\le i\le n$, all of $e_{n,0},\ldots,e_{n,i-1}$ equal the corresponding fixed errors. Hence,
with the empty sum interpreted as zero,
\begin{align*}
x_{n,i}^2&=x_{n,0}^2+\sum_{j=0}^{i-1}(x_{n,j+1}^2-x_{n,j}^2)\\
&=A_n+\sum_{j=0}^{i-1}(d_n+e_{n,j})\\
&=A_n+id_n+\sum_{j=0}^{i-1}e_j\\
&=A_n+id_n+E_i.
\end{align*}
Thus \eqref{eq:prefix} holds on the entire initial segment $0\le i\le n$. There is no assertion
that the realizing sequences themselves have a common initial square or a common $d$.

It remains to show the lower bound for the realizing gap parameter. For $j=0$ we have
$x_{n,j}=x_{n,0}+0$. Suppose $x_{n,j}\ge x_{n,0}+j$ for some $j<\ell_n-1$. Since the roots are
strictly increasing integers,
\begin{align*}
x_{n,j+1}&\ge x_{n,j}+1\\
&\ge x_{n,0}+j+1\\
&\ge j+1,
\end{align*}
where the final inequality uses $x_{n,0}\ge 0$. Induction yields $x_{n,j}\ge x_{n,0}+j\ge j$
for every $0\le j<\ell_n$. In particular $x_{n,\ell_n-1}\ge\ell_n-1$. Since
$x_{n,\ell_n-2}\le x_{n,\ell_n-1}-1$, the last gap satisfies
\begin{align*}
d_n+C&\ge x_{n,\ell_n-1}^2-x_{n,\ell_n-2}^2\\
&\ge x_{n,\ell_n-1}^2-(x_{n,\ell_n-1}-1)^2\\
&=2x_{n,\ell_n-1}-1\\
&\ge 2\ell_n-3\ge 2n+1.
\end{align*}
Thus $d_n\ge 2n+1-C$. Given any real $D$, for every integer $n>(D+C-1)/2$ the right-hand side
exceeds $D$. Therefore $d_n\to+\infty$. This also establishes that $d_n$ is unbounded on every
infinite subsequence of realizing indices, a fact required in both later finiteness steps.
\end{proof}

\section{Inclusive Cycling and Exact Signed Reconstruction}

\begin{definition}[Inclusive clock]\label{def:clock}
For a clock dimension $m\ge 1$ and integer $v>0$, define its inclusive landing and full carry
by
\[
\rho_m(v)=(v-1)\bmod m,\qquad \kappa_m(v)=\left\lfloor\frac{v-1}{m}\right\rfloor,
\]
where $0\le\rho_m(v)\le m-1$.
\end{definition}

\begin{lemma}[Clock inverse and equality of complete states]\label{lem:clock}
For every integer $v>0$, the two clock quantities recover $v$ by \eqref{eq:clock}. On signed
integers, retaining the sign and assigning zero its own neutral state yields an injective and
invertible representation of every integer.
\end{lemma}

\begin{proof}
By Euclidean division,
\begin{equation}\label{eq:clock}
v=m\kappa_m(v)+\rho_m(v)+1.
\end{equation}
For a signed integer $F\ne 0$, retain the triple
\[
\mathcal{C}_m(F)=\bigl(\sgn(F),\kappa_m(|F|),\rho_m(|F|)\bigr).
\]
Zero has its own neutral state. For a nonzero signed value, the inequalities defining the
carry are
\begin{align*}
m\kappa_m(|F|)&\le|F|-1<m(\kappa_m(|F|)+1),\\
0&\le|F|-1-m\kappa_m(|F|)<m.
\end{align*}
The second integer is exactly $\rho_m(|F|)$; its equality to the landing follows from
uniqueness of the remainder in Euclidean division. The carry is a nonnegative integer because
$|F|-1\ge 0$. In detail,
\begin{align*}
|F|-1&=m\kappa_m(|F|)+\rho_m(|F|),\\
|F|&=m\kappa_m(|F|)+\rho_m(|F|)+1,\\
F&=\sgn(F)\,|F|\\
&=\sgn(F)\bigl(m\kappa_m(|F|)+\rho_m(|F|)+1\bigr).
\end{align*}
Conversely, fix any sign $\sigma\in\{-1,1\}$, any integer $K\ge 0$ and any integer $0\le R<m$.
The reconstructed number $F=\sigma(mK+R+1)$ is nonzero. Its magnitude satisfies
\begin{align*}
|F|-1&=mK+R,\\
\left\lfloor\frac{|F|-1}{m}\right\rfloor&=K+\left\lfloor\frac{R}{m}\right\rfloor=K,\\
|F|-1-mK&=R.
\end{align*}
Thus the prescribed carry and landing are recovered; its sign is $\sigma$. The neutral state
corresponds exactly to $F=0$ and cannot be equal to a nonzero state. Formula \eqref{eq:clock}
gives the inverse $F=\sgn(F)(m\kappa_m(|F|)+\rho_m(|F|)+1)$. Hence equality of complete states
is equivalent to equality of the original integers. Equality of landings alone is not
sufficient: for any positive $v$, $\rho_m(v+m)=\rho_m(v)$ but $\kappa_m(v+m)=\kappa_m(v)+1$. In
the proof below equality is always equality of complete signed states.
\end{proof}

\begin{proposition}[Complementary equality of two states]\label{prop:states}
Let $a\in\Z$, $b\in\Z_{\ge 1}$ and let $E,E',i,i'\in\Z$. Set $F=bE-ai$ and $F'=bE'-ai'$. If $F$
and $F'$ have identical complete clock states, then $E'-E=(a/b)(i'-i)$. Conversely this
equality implies equality of the complete states.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:clock}, identical complete states yield
\begin{align*}
F&=F',\\
b(E'-E)&=a(i'-i),\\
E'-E&=\frac{a}{b}(i'-i)\qquad(b>0).
\end{align*}
Conversely, multiplication of $E'-E=(a/b)(i'-i)$ by the nonzero integer $b$ gives
$b(E'-E)=a(i'-i)$. Rearrangement yields $bE'-ai'=bE-ai$, hence $F'=F$. Their signs, magnitudes,
carries and landings coincide by definition (or both are the neutral state). Thus equality of
full states is precisely equality on the same rational line, with no discarded multiple of the
clock dimension.
\end{proof}

\section{Collinearity of the Bounded-Step Cumulative Graph}

\begin{lemma}[Arbitrary finite collinear configurations]\label{lem:collinear}
Let $E_i\in\Z$ for $i\ge 0$, where $E_0=0$ and $0\le E_{i+1}-E_i\le C$. For every integer
$k\ge 2$, there exist $k$ distinct indices $i_1<\cdots<i_k$ and $\mu,\nu\in\Q$ with
\begin{equation}\label{eq:line}
E_{i_j}=\mu i_j+\nu\qquad(1\le j\le k).
\end{equation}
Moreover $0\le\mu\le C$.
\end{lemma}

\begin{proof}
This is the bounded-step planar collinearity property (cf. Ramsey's theorem discussed
in~\cite{MoreiraRichter}). We give a direct proof for the present graph, using the signed clock
states.

Assume that no $k$ distinct graph points are collinear. For each integer $a$ and positive
integer $b$, define the complementary vector difference
\[
F_i=bE_i-ai.
\]
If $F_i=h$ for $k$ distinct indices, the inverse equation $E_i=(a/b)i+h/b$ makes the
corresponding points collinear. Thus every integer value of $F_i$ occurs at most $k-1$ times.
Equivalently, its complete clock state, for $m=C+1$, occurs at most $k-1$ times.

This means, in quantified form,
\begin{equation}\label{eq:mult}
\forall a\in\Z\ \forall b\in\Z_{\ge 1}\ \forall h\in\Z:\quad
\#\{i\ge 0:bE_i-ai=h\}\le k-1.
\end{equation}
The dimension $m=C+1$ is fixed; $a,b$ are allowed to depend on the limiting information
subsequently extracted. For the next argument fix an arbitrary pair $a,b$.

For each fixed pair $(a,b)$ and each real $M\ge 0$, the number of distinct integers in
$[-M,M]$ equals $2\lfloor M\rfloor+1$. Under the assumption on multiplicities,
\begin{align*}
\#\{i\ge 0:|F_i|\le M\}&=\sum_{h=-\lfloor M\rfloor}^{\lfloor M\rfloor}\#\{i\ge 0:F_i=h\}\\
&\le(k-1)(2\lfloor M\rfloor+1)<\infty.
\end{align*}
Hence there is an index $I_M$ such that $|F_i|>M$ for every $i\ge I_M$ (take one plus the
largest exceptional index if the set is nonempty, and take zero otherwise). This proves
$|F_i|\to\infty$. On the other hand,
\begin{align*}
F_{i+1}-F_i&=b(E_{i+1}-E_i)-a,\\
|F_{i+1}-F_i|&\le bC+|a|=:J.
\end{align*}
For all $i\ge I_J$ we have $|F_i|>J$ and $|F_{i+1}|>J$. If $F_i>0$ and $F_{i+1}<0$, then
\[
|F_{i+1}-F_i|=F_i-F_{i+1}=|F_i|+|F_{i+1}|>2J\ge J.
\]
If $F_i<0$ and $F_{i+1}>0$, then
\[
|F_{i+1}-F_i|=F_{i+1}-F_i=|F_i|+|F_{i+1}|>2J\ge J.
\]
Both contradict the increment bound. The values are nonzero on this tail, so successive equal
signs imply a single sign throughout the tail. Thus $F_i$ has a fixed sign for all sufficiently
large $i$. Since $i>0$ and $b>0$, this proves that $E_i/i-a/b$ eventually has a fixed strict
sign for every rational $a/b$.

To translate the sign statement, for $i\ge 1$ divide $F_i=bE_i-ai$ by the strictly positive
number $bi$:
\begin{align*}
\frac{F_i}{bi}&=\frac{bE_i-ai}{bi}\\
&=\frac{E_i}{i}-\frac{a}{b}.
\end{align*}
The signs agree since the denominator is positive. In particular every rational threshold is
eventually strictly on one side of $E_i/i$.

By telescoping the bounded differences,
\begin{align*}
E_i&=E_0+\sum_{j=0}^{i-1}(E_{j+1}-E_j)\\
&=\sum_{j=0}^{i-1}(E_{j+1}-E_j),\\
0&\le E_i\le\sum_{j=0}^{i-1}C=Ci.
\end{align*}
For $i\ge 1$ put $v_i=E_i/i$, so that $0\le v_i\le C$. Define
\begin{align*}
\lambda_-&=\liminf_{i\to\infty}v_i=\lim_{j\to\infty}\inf_{i\ge j}v_i,\\
\lambda_+&=\limsup_{i\to\infty}v_i=\lim_{j\to\infty}\sup_{i\ge j}v_i.
\end{align*}
Both limits exist by bounded monotonicity of the tail infima and suprema. Suppose
$\lambda_-<\lambda_+$. Choose a rational $a/b$ strictly between them, with $b>0$. If only
finitely many $v_i$ were less than $a/b$, then a tail would satisfy $v_i\ge a/b$, giving
$\lambda_-\ge a/b$, a contradiction. If only finitely many $v_i$ were greater than $a/b$, the
analogous argument would give $\lambda_+\le a/b$. Thus $v_i-a/b$ takes both positive and
negative values arbitrarily far out, contrary to the eventual strict sign property. It follows
that
\[
\lambda_-=\lambda_+=:\lambda,\qquad 0\le\lambda\le C.
\]
For every $\epsilon>0$ the tail infima and suprema are eventually within $\epsilon$ of
$\lambda$, so $v_i\to\lambda$.

Choose $\epsilon=1/(8k)>0$. The relevant order of choices is important: the limiting number
$\lambda$ was obtained from the eventual sign property for every rational threshold. We may
therefore now choose a rational approximation to $\lambda$ and still apply \eqref{eq:mult} to
the selected pair. We next construct a pair of integers $a,b$, with $b>0$, such that
$|b\lambda-a|<\epsilon$. Take an integer $M>1/\epsilon$, and consider
\[
\theta_j=j\lambda-\lfloor j\lambda\rfloor\in[0,1)\qquad(0\le j\le M).
\]
The $M$ half-open intervals $[q/M,(q+1)/M)$ for $0\le q<M$ partition $[0,1)$. There are $M+1$
numbers $\theta_j$, counted with their indices, so two, say $\theta_u,\theta_v$ with
$0\le u<v\le M$, lie in one interval. Set
\begin{align*}
b&=v-u\in\{1,\ldots,M\},\\
a&=\lfloor v\lambda\rfloor-\lfloor u\lambda\rfloor\in\Z.
\end{align*}
Then
\begin{align*}
b\lambda-a&=(v-u)\lambda-\lfloor v\lambda\rfloor+\lfloor u\lambda\rfloor\\
&=\theta_v-\theta_u,\\
|b\lambda-a|&<1/M<\epsilon.
\end{align*}
This construction applies also when $\lambda$ is rational. Fix this pair. For some $i_0\ge 1$
and every $i\ge i_0$, convergence gives $|b(E_i/i-\lambda)|<\epsilon$. Therefore
\begin{align*}
|F_i|&=i\left|b\frac{E_i}{i}-a\right|\\
&\le i\left(\left|b\frac{E_i}{i}-b\lambda\right|+|b\lambda-a|\right)\\
&<2\epsilon i=\frac{i}{4k}.
\end{align*}
For $i_0\le i\le N$, all $F_i$ belong to the interval $[-N/(4k),N/(4k)]$, containing at most
$N/(2k)+1$ integers. Since each value occurs at most $k-1$ times,
\[
N-i_0+1\le(k-1)\left(\frac{N}{2k}+1\right).
\]
For $N\ge i_0$ division by the positive integer $N$ gives
\[
1-\frac{i_0-1}{N}\le\frac{k-1}{2k}+\frac{k-1}{N}.
\]
Since $k$ and $i_0$ are fixed, both fractions with denominator $N$ tend to zero. The limiting
inequality is
\[
1\le\frac{k-1}{2k}=\frac12-\frac{1}{2k}<1,
\]
a contradiction.

It follows that there exist $k$ distinct indices with a common full reconstructed value
$F_i=h$, for some $(a,b)$. Taking $\mu=a/b$ and $\nu=h/b$ gives \eqref{eq:line}. Alternatively,
these coefficients are determined by any two of the collinear graph points, so they are
rational. For $i_1<i_k$, summation of the bounded increments gives
\[
0\le E_{i_k}-E_{i_1}\le C(i_k-i_1).
\]
Dividing by $i_k-i_1>0$ gives $0\le\mu\le C$.
\end{proof}

\section{Finiteness for Six Quadratic Channels}

The next result uses Faltings' theorem as an established theorem, not as a conjectural uniform
bound. We record the geometric hypotheses and check them directly for the equations used in
this proof.

\begin{lemma}[Fixed genus-two equation]\label{lem:genus}
If $c\in\Q\setminus\{0\}$ and $r_1,\ldots,r_6\in\Q$ are distinct, then only finitely many
$t\in\Q$ satisfy
\[
y^2=c\prod_{j=1}^{6}(t-r_j)\quad\text{for some }y\in\Q.
\]
\end{lemma}

\begin{proof}
Write $f(T)=c\prod_{j=1}^{6}(T-r_j)$. Its leading coefficient is $c\ne 0$. At a root $r_j$,
\begin{align*}
f(r_j)&=0,\\
f'(r_j)&=c\prod_{\substack{1\le k\le 6\\ k\ne j}}(r_j-r_k)\ne 0.
\end{align*}
Therefore $f$ is squarefree. Consider the affine curve $G(T,Y)=Y^2-f(T)=0$. Its partial
derivatives are
\[
\frac{\partial G}{\partial T}=-f'(T),\qquad\frac{\partial G}{\partial Y}=2Y.
\]
A singular point would have $Y=0$, $f(T)=0$ and $f'(T)=0$, which is impossible by the displayed
derivative at the roots. This proves smoothness on the affine chart over $\Qbar$.

To justify the squarefree obstruction also in the rational function field, suppose that
$f(T)=(u(T)/v(T))^2$ with nonzero coprime $u,v\in\Qbar[T]$. Multiplication by $v^2$ gives
\[
f(T)v(T)^2=u(T)^2.
\]
For a fixed root $r_j$, let $\ord_{r_j}$ be the multiplicity of the factor $T-r_j$ in a nonzero
polynomial. Taking that multiplicity on both sides yields
\begin{align*}
\ord_{r_j}(fv^2)&=\ord_{r_j}(f)+2\ord_{r_j}(v)\\
&=1+2\ord_{r_j}(v),\\
\ord_{r_j}(u^2)&=2\ord_{r_j}(u).
\end{align*}
The first integer is odd, whereas the second is even. They cannot be equal. Thus $f$ is not a
square in $\Qbar(T)$. Thus $Y^2-f(T)$ is irreducible in $\Qbar(T)[Y]$. Its function field
defines a geometrically integral double cover of $\PP^1$, with coordinate map $(T,Y)\mapsto T$.

At a root $T=r_j$, we have $f(T)=(T-r_j)g_j(T)$ where $g_j(r_j)\ne 0$. In the local ring,
\[
T-r_j=Y^2/g_j(T).
\]
Since $g_j$ is a unit there and the curve is smooth, $Y$ is a local parameter, and $T-r_j$ has
order two. The ramification index is two at each of these six points. Away from the roots on
the affine chart, $Y\ne 0$, so the derivative with respect to $Y$ is nonzero and the map is
unramified.

To check infinity, put $U=1/T$ and $V=Y/T^3$ on the overlapping chart. The equation transforms
as follows:
\begin{align*}
V^2&=Y^2/T^6\\
&=c\prod_{j=1}^{6}(T-r_j)/T^6\\
&=c\prod_{j=1}^{6}(1-r_jU).
\end{align*}
At $U=0$ this gives $V^2=c$. Over $\Qbar$ the two points have $V=\pm\sqrt{c}\ne 0$, and the
derivative with respect to $V$ equals $2V\ne 0$. Thus the chart is smooth and the cover is
unramified at both points at infinity. The two affine charts cover the base $\PP^1$: the first
chart covers all finite $T$, and the second covers $T=\infty$ using $U=0$. Each chart is finite
over its base chart, because its equation is monic of degree two in the second coordinate. The
transition $U=1/T$, $V=Y/T^3$ is invertible for $T\ne 0$. Gluing gives a finite degree-two
morphism to $\PP^1$; as a finite morphism to a projective curve it has projective source. The
affine and infinity checks above show that the resulting curve is smooth over $\Qbar$. Its
function field is geometrically integral by irreducibility. The cover is separable since the
characteristic is zero and the quadratic extension has degree two. At the six finite roots the
ramification index is two; at every other point, including both points at infinity, the index
is one. These points exhaust the base.

Let $g$ denote the genus of that smooth projective curve. The Riemann--Hurwitz formula for its
separable degree-two map to $\PP^1$ gives
\begin{align*}
2g-2&=2(2g(\PP^1)-2)+\sum_P(e_P-1)\\
&=2(2\cdot 0-2)+6(2-1)\\
&=-4+6=2.
\end{align*}
Hence $2g=4$ and $g=2$. Every rational affine solution belongs to the smooth projective curve
over $\Q$. The precise arithmetic input is the following form of Faltings'
theorem~\cite{Faltings1983}: the set of rational points on a smooth projective geometrically
integral curve of genus greater than one over a number field is finite. The base field here is
$\Q$, which is a number field. The preceding calculations give smoothness, projectivity,
geometric integrality and $g=2>1$. Thus every hypothesis is satisfied. Applying the theorem
yields a finite set of rational points on this fixed curve. The first coordinates of its
rational affine points form a finite set as well. No uniform estimate on the number of points
of varying curves is needed.
\end{proof}

\section{First Six-Position Reconstruction}

Assume \eqref{eq:negation}. Fix its diameter $C$ and apply Lemma~\ref{lem:word}, obtaining the
fixed $E_i$ and actual realizing sequences of lengths $\ell_n\ge n+2$ with
\begin{equation}\label{eq:dlower}
d_n\ge 2n+1-C.
\end{equation}
For reference, all later realizations use exactly this one infinite error word. The identity
\eqref{eq:prefix} holds for $0\le i\le n$; it need not hold beyond $n$.

\begin{proposition}[Finite normalized first coordinates]\label{prop:first}
There exist fixed rational numbers $\tau,B$ and an infinite set
$\mathcal{I}\subseteq\Z_{\ge 1}$ such that for every $n\in\mathcal{I}$,
\begin{equation}\label{eq:affine}
A_n=\tau d_n+B.
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:collinear} with $k=6$. Fix distinct indices $i_1<\cdots<i_6$ and rational
$\mu,\nu$ with $E_{i_j}=\mu i_j+\nu$. For $n\ge i_6$, \eqref{eq:prefix} gives
\begin{align*}
W_{x_{n,i_j}}&=A_n+i_jd_n+E_{i_j}\\
&=(A_n+\nu)+i_j(d_n+\mu).
\end{align*}
Put
\[
B_n=A_n+\nu,\qquad D_n=d_n+\mu,\qquad t_n=B_n/D_n.
\]
Since $d_n\ge 1$ and $\mu\ge 0$, $D_n>0$. Both $B_n$ and $D_n$ are rational because
$A_n,d_n\in\Z$ and $\mu,\nu\in\Q$. Since $D_n\ne 0$, the quotient $t_n\in\Q$ is defined.
Dividing the exact equation at the $j$th position by $D_n$ gives
\begin{align*}
\frac{x_{n,i_j}^2}{D_n}&=\frac{A_n+\nu+i_j(d_n+\mu)}{d_n+\mu}\\
&=\frac{B_n}{D_n}+i_j=t_n+i_j.
\end{align*}
In the wall notation, for $1\le j\le 6$,
\[
t_n+i_j=\frac{W_{x_{n,i_j}}}{D_n}.
\]
Multiplying all six channels and using Lemma~\ref{lem:wall},
\begin{align*}
\prod_{j=1}^{6}(t_n+i_j)&=\frac{\prod_{j=1}^{6}W_{x_{n,i_j}}}{D_n^6}\\
&=\frac{\prod_{j=1}^{6}x_{n,i_j}^2}{D_n^6}\\
&=\left(\frac{\prod_{j=1}^{6}x_{n,i_j}}{D_n^3}\right)^2.
\end{align*}
Thus with $Y_n=\prod_{j=1}^{6}x_{n,i_j}/D_n^3\in\Q$ we obtain
\begin{equation}\label{eq:curve1}
Y_n^2=\prod_{j=1}^{6}(t_n+i_j).
\end{equation}
The defining polynomial is
\[
f_1(T)=(T+i_1)(T+i_2)(T+i_3)(T+i_4)(T+i_5)(T+i_6).
\]
It has leading coefficient $1$ and derivative at each root
\[
f_1'(-i_j)=\prod_{k\ne j}(i_k-i_j)\ne 0,
\]
since the six indices are distinct. Its discriminant is $\prod_{j<k}(i_k-i_j)^2\ne 0$. These
are fixed integers determined by the infinite error word, not by the particular realizing index
$n$. The polynomial and its distinct roots $-i_1,\ldots,-i_6$ are fixed independently of $n$.
By Lemma~\ref{lem:genus}, $t_n$ takes values in a finite subset of $\Q$. Let
$\mathcal{T}\subset\Q$ be that finite set of permitted $t$-coordinates. Then
\[
\{n\ge i_6\}=\bigcup_{t\in\mathcal{T}}\{n\ge i_6:t_n=t\}.
\]
If every set on the right were finite, the left side would be finite, a contradiction. Thus
there is $\tau\in\mathcal{T}$ such that $\mathcal{I}=\{n\ge i_6:t_n=\tau\}$ is infinite. Along
this subsequence $n\to\infty$ and $d_n\to\infty$ still hold.

For $n\in\mathcal{I}$, multiply $t_n=\tau$ by the nonzero $D_n$:
\begin{align*}
B_n&=\tau D_n,\\
A_n+\nu&=\tau(d_n+\mu),\\
A_n+\nu&=\tau d_n+\tau\mu,\\
A_n&=\tau d_n+\tau\mu-\nu.
\end{align*}
With $B=\tau\mu-\nu$, equation \eqref{eq:affine} follows. Since $\tau,\mu,\nu$ are fixed
rationals, $B$ is a fixed rational. The set $\mathcal{I}$ is infinite by construction,
completing the proposition.
\end{proof}

\section{Backward Reconstruction of the Full Sequence}

\begin{proposition}[Separated quadratic channels]\label{prop:channels}
For the fixed $\tau,B,\mathcal{I}$ of Proposition~\ref{prop:first}, there is an integer
$i_0\ge 1$ and a sequence $(h_i)_{i\ge i_0}$ of fixed rational numbers such that for every
$n\in\mathcal{I}$ and every $i_0\le i\le n$ the exact identity \eqref{eq:separated} holds.
\end{proposition}

\begin{proof}
Use \eqref{eq:affine}. Substitution into \eqref{eq:prefix}, for every $0\le i\le n$, gives
\begin{align*}
x_{n,i}^2&=A_n+id_n+E_i\\
&=(\tau d_n+B)+id_n+E_i\\
&=(\tau+i)d_n+B+E_i.
\end{align*}
In particular,
\begin{equation}\label{eq:subst}
x_{n,i}^2=(\tau+i)d_n+B+E_i.
\end{equation}
Choose one integer $i_0\ge 1$ such that $\tau+i_0>0$. For all $i\ge i_0$ define
\begin{equation}\label{eq:hdef}
h_i=\frac{B+E_i}{\tau+i}\in\Q.
\end{equation}
The denominator is strictly positive for every $i\ge i_0$, because $\tau+i\ge\tau+i_0>0$. By
definition,
\begin{align*}
(\tau+i)h_i&=B+E_i,\\
(\tau+i)d_n+B+E_i&=(\tau+i)d_n+(\tau+i)h_i\\
&=(\tau+i)(d_n+h_i).
\end{align*}
The complete reconstructed equation is now
\begin{equation}\label{eq:separated}
W_{x_{n,i}}=(\tau+i)(d_n+h_i)\qquad(n\in\mathcal{I},\ i_0\le i\le n).
\end{equation}
All $h_i$ are fixed independently of the realizing sequence. Equation \eqref{eq:separated}
retains every original integer coordinate for which it is defined. More explicitly, for each
fixed $i\ge i_0$ and every $n\in\mathcal{I}$ with $n\ge i$, the right-hand side is the square of
the actual integer $x_{n,i}$; this is stronger than merely asserting an equality of real
quadratic values.
\end{proof}

\section{Second Six-Position Reconstruction}

\begin{proposition}[Finiteness of the reconstructed arithmetic states]\label{prop:five}
The sequence $(h_i)_{i\ge i_0}$ of Proposition~\ref{prop:channels} takes at most five distinct
values.
\end{proposition}

\begin{proof}
Suppose that $\{h_i:i\ge i_0\}$ contains at least six distinct values. Choose six fixed
distinct indices $j_1<\cdots<j_6$, all at least $i_0$, with pairwise distinct $h_{j_r}$. For
every $n\in\mathcal{I}$ with $n\ge j_6$, multiply \eqref{eq:separated} at these indices:
\begin{align*}
\prod_{r=1}^{6}W_{x_{n,j_r}}&=\prod_{r=1}^{6}\bigl((\tau+j_r)(d_n+h_{j_r})\bigr)\\
&=\left(\prod_{r=1}^{6}(\tau+j_r)\right)\prod_{r=1}^{6}(d_n+h_{j_r}).
\end{align*}
Set $Z_n=\prod_{r=1}^{6}x_{n,j_r}\in\Z_{\ge 0}$ and
$\Lambda=\prod_{r=1}^{6}(\tau+j_r)\in\Q_{>0}$. Since $\prod W_{x_{n,j_r}}=Z_n^2$, we obtain
\begin{equation}\label{eq:curve2}
Z_n^2=\Lambda\prod_{r=1}^{6}(d_n+h_{j_r}).
\end{equation}
The polynomial in this application is
\[
f_2(T)=\Lambda\prod_{r=1}^{6}(T+h_{j_r}),
\]
whose leading coefficient is nonzero because every factor of $\Lambda$ is strictly positive.
Its derivative at a root is
\[
f_2'(-h_{j_r})=\Lambda\prod_{s\ne r}(h_{j_s}-h_{j_r})\ne 0.
\]
In particular $f_2$ is squarefree; its discriminant is
$\Lambda^{10}\prod_{r<s}(h_{j_s}-h_{j_r})^2\ne 0$. The six roots $-h_{j_r}$ are distinct
rational numbers. All coefficients are fixed independently of $n$. Lemma~\ref{lem:genus}
applied to \eqref{eq:curve2} therefore implies that $d_n$ lies in a finite set for all
$n\in\mathcal{I}$ with $n\ge j_6$. Indeed, write $\mathcal{D}$ for the finite set of rational
first coordinates of affine rational points of $Y^2=f_2(T)$. The set is nonempty because
$\mathcal{I}$ contains indices $n\ge j_6$. Let $D_{\max}=\max\mathcal{D}$. For every
$n\in\mathcal{I}$ with $n\ge j_6$, the point $(d_n,Z_n)$ lies on this curve, so
\[
2n+1-C\le d_n\le D_{\max}.
\]
It follows that $n\le(D_{\max}+C-1)/2$, which leaves only finitely many indices. But
$\mathcal{I}\cap[j_6,\infty)$ is infinite. This contradiction proves that six distinct values
of $h_i$ cannot occur. We conclude that
\begin{equation}\label{eq:five}
\#\{h_i:i\ge i_0\}\le 5.
\end{equation}
\end{proof}

\section{Combinatorial Closure and Proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Under assumption \eqref{eq:negation}, Propositions~\ref{prop:first}--\ref{prop:five} are
established. In particular, the entire tail of the infinite error word has at most five
reconstructed rational states. Color the integers $i\ge i_0$ by their values $h_i$. By
\eqref{eq:five}, list the distinct values as $h^{(1)},\ldots,h^{(q)}$, with $1\le q\le 5$.
Assign color $c(i)=a$ precisely when $h_i=h^{(a)}$. Van der Waerden's
theorem~\cite{vdW1927} in its finite form states that there exists an integer $V=V(5,4)$ such
that any coloring of $\{0,\ldots,V-1\}$ with at most five colors has a monochromatic arithmetic
progression of length four with positive integral step. Apply it to $c(i_0+j)$ for
$0\le j<V$. This supplies an integer $i\ge i_0$ and $s\in\Z_{\ge 1}$, with
$i+3s\le i_0+V-1$, such that
\[
h_i=h_{i+s}=h_{i+2s}=h_{i+3s}=:h.
\]
The four indices and the common value $h$ are fixed before choosing a realizing sequence.
Select $n\in\mathcal{I}$ satisfying
\[
n\ge i+3s,\qquad 2n+1-C>-h.
\]
Such an index exists since $\mathcal{I}$ is unbounded. The latter inequality ensures
$d_n+h\ge 2n+1-C+h>0$. Thus all four positions lie in the same actual square sequence, and
their reconstructed difference will be strictly positive. Equation \eqref{eq:separated} gives,
for $r=0,1,2,3$,
\begin{equation}\label{eq:four}
x_{n,i+rs}^2=(\tau+i+rs)(d_n+h).
\end{equation}
Writing $M_n=d_n+h>0$, the four individual equations are
\begin{align*}
x_{n,i}^2&=(\tau+i)M_n,\\
x_{n,i+s}^2&=(\tau+i+s)M_n,\\
x_{n,i+2s}^2&=(\tau+i+2s)M_n,\\
x_{n,i+3s}^2&=(\tau+i+3s)M_n.
\end{align*}
Every left side is an integer square by construction; it is not being inferred solely from the
rational expressions. Subtracting consecutive reconstructed positions for $r=0,1,2$ yields
\begin{align*}
x_{n,i+(r+1)s}^2-x_{n,i+rs}^2&=\bigl((\tau+i+(r+1)s)-(\tau+i+rs)\bigr)(d_n+h)\\
&=s(d_n+h)>0.
\end{align*}
In particular the three differences equal one and the same positive number $sM_n$. Since
$x_{n,i+s}$ and $x_{n,i}$ are integers, $sM_n=x_{n,i+s}^2-x_{n,i}^2\in\Z_{\ge 1}$. Set
$a_0=x_{n,i}^2$ and $\delta=sM_n$. The first difference gives $x_{n,i+s}^2=a_0+\delta$.
Substitution into the next two differences gives
\begin{align*}
x_{n,i+2s}^2&=x_{n,i+s}^2+\delta\\
&=a_0+\delta+\delta\\
&=a_0+2\delta,\\
x_{n,i+3s}^2&=x_{n,i+2s}^2+\delta\\
&=a_0+2\delta+\delta\\
&=a_0+3\delta.
\end{align*}
The four entries are therefore $a_0,a_0+\delta,a_0+2\delta,a_0+3\delta$. Every entry is a
nonnegative integer square, and $\delta>0$ makes them pairwise distinct. The classical
Fermat--Euler theorem states that no nonconstant four-term arithmetic progression consists of
rational squares, and in particular none consists of integer squares~\cite{BFS2003,Conrad}.
Applying it to the four reconstructed entries yields a contradiction.

The assumption of unbounded length for fixed $C$ is false. Hence the lengths of all sequences
satisfying \eqref{eq:sqgap} for this $C$, with $d$ and the roots unrestricted, form a bounded
subset of the positive integers. For precision, let $\mathcal{L}_C$ be the set of all positive
integer lengths realizable for this $C$, allowing every $d\ge 1$ and all nonnegative increasing
integer roots. It is nonempty (a one-term sequence always qualifies). The contradiction shows
it is bounded. Consequently $\mathcal{L}_C$ is a finite nonempty set of positive integers, and
we may take
\[
K(C):=\max\mathcal{L}_C\in\Z_{\ge 1}.
\]
For every original admissible sequence its length belongs to $\mathcal{L}_C$, so $\ell\le
K(C)$. This bound is defined solely by $C$ and not by any individual realizing sequence. Since
$C$ was arbitrary, the conclusion holds for every nonnegative integer $C$.
\end{proof}

\section{Independent Arithmetic Verification of Closure}

The last contradiction can also be obtained directly from unique factorization, without
invoking van der Waerden's theorem or the four-square theorem at the closure stage. We give
this verification of the same reconstructed state condition; the two applications of Faltings'
theorem remain unchanged.

\begin{definition}[Squarefree part]\label{def:sf}
For a positive integer $v$, write its prime factorization as $v=\prod_p p^{e_p}$, with only
finitely many nonzero exponents. Define
\[
\sqf(v)=\prod_{p:e_p\text{ odd}}p.
\]
A positive integer is squarefree if every prime appears with exponent at most one.
\end{definition}

\begin{lemma}[Integer reconstruction from a rational square ratio]\label{lem:ratio}
Let $u,v\in\Z_{\ge 1}$. If $u/v$ is the square of a rational number, then $\sqf(u)=\sqf(v)$. In
that case $u=da^2$ and $v=db^2$ for the same positive squarefree integer $d$ and positive
integers $a,b$.
\end{lemma}

\begin{proof}
By hypothesis write $u/v=(r/s)^2$ for positive integers $r,s$. The equality implies
\begin{align*}
\frac{u}{v}&=\frac{r^2}{s^2},\\
us^2&=vr^2.
\end{align*}
Fix any prime $p$ and take its exponent in both sides. Unique factorization gives
\begin{align*}
v_p(u)+2v_p(s)&=v_p(v)+2v_p(r),\\
v_p(u)-v_p(v)&=2(v_p(r)-v_p(s)),\\
v_p(u)&\equiv v_p(v)\pmod 2.
\end{align*}
Thus $p$ occurs in $\sqf(u)$ exactly when it occurs in $\sqf(v)$. As this holds for every
prime, those two squarefree parts are equal, say to $d$. Now write
$v_p(u)=2\alpha_p+\epsilon_p$ with $\epsilon_p\in\{0,1\}$. Then
\begin{align*}
u&=\prod_p p^{2\alpha_p+\epsilon_p}\\
&=\left(\prod_p p^{\epsilon_p}\right)\left(\prod_p p^{\alpha_p}\right)^2\\
&=da^2,
\end{align*}
where $a=\prod_p p^{\alpha_p}\in\Z_{\ge 1}$. The identical calculation for $v$ gives $v=db^2$.
No condition that $r,s$ be coprime is needed for the parity conclusion.
\end{proof}

\begin{proposition}[A finite-state tail is impossible]\label{prop:tail}
Under the hypotheses of Proposition~\ref{prop:channels}, with actual simultaneous
integer-square realizations and $d_n\to\infty$ on the infinite set $\mathcal{I}$, the set
$\{h_i:i\ge i_0\}$ cannot be finite.
\end{proposition}

\begin{proof}
Suppose it is finite and list its values as $h^{(1)},\ldots,h^{(q)}$ with $1\le q<\infty$.
Choose one index $j_a\ge i_0$ with $h_{j_a}=h^{(a)}$ for each $1\le a\le q$. Fix any $i\ge i_0$
and let $a$ be its color, so that $h_i=h_{j_a}$. Choose $n\in\mathcal{I}$ sufficiently large
that
\begin{align*}
n&\ge\max(i,j_a),\\
d_n+h^{(a)}&>0.
\end{align*}
Such an $n$ exists: the set $\mathcal{I}$ is unbounded and $d_n\ge 2n+1-C$. By
\eqref{eq:separated},
\begin{align*}
x_{n,i}^2&=(\tau+i)(d_n+h^{(a)}),\\
x_{n,j_a}^2&=(\tau+j_a)(d_n+h^{(a)}).
\end{align*}
Both right-hand sides are strictly positive by the choice of $i_0$ and $n$. Dividing the first
equality by the second and canceling their nonzero common factor gives
\begin{equation}\label{eq:ratio}
\left(\frac{x_{n,i}}{x_{n,j_a}}\right)^2=\frac{\tau+i}{\tau+j_a}.
\end{equation}
The ratio is a rational square because the roots are integers and the denominator is nonzero.
Write $\tau=u/v$, with $u\in\Z$, $v\in\Z_{\ge 1}$. For every $i\ge i_0$ define the integer
$M_i=u+vi$. Since $\tau+i>0$,
\begin{align*}
M_i&=v(\tau+i)>0,\\
\frac{\tau+i}{\tau+j_a}&=\frac{u+vi}{u+vj_a}=\frac{M_i}{M_{j_a}}.
\end{align*}
Lemma~\ref{lem:ratio} and \eqref{eq:ratio} imply
\[
M_i=d_at_i^2,\qquad d_a=\sqf(M_{j_a}),\quad t_i\in\Z_{\ge 1}.
\]
Here each $d_a\ge 1$ is fixed after its representative index is chosen. For an integer
$T\ge i_0$, every $i_0\le i\le T$ satisfies
\begin{align*}
d_at_i^2&=M_i=u+vi\le|u|+vT,\\
t_i^2&\le\frac{|u|+vT}{d_a},\\
1\le t_i&\le\left\lfloor\sqrt{\frac{|u|+vT}{d_a}}\right\rfloor.
\end{align*}
For a fixed $a$ the positive integer $t_i$ determines $i$ uniquely. Indeed, if two indices have
the same $t_i$, then $u+vi=u+vi'$, hence $v(i-i')=0$, hence $i=i'$ since $v>0$. The number of
indices with color $a$ in $[i_0,T]$ is therefore at most the displayed floor. Summing over
colors yields
\begin{align*}
T-i_0+1&=\sum_{a=1}^{q}\#\{i_0\le i\le T:h_i=h^{(a)}\}\\
&\le\sum_{a=1}^{q}\left\lfloor\sqrt{\frac{|u|+vT}{d_a}}\right\rfloor\\
&\le q\sqrt{|u|+vT},
\end{align*}
where the last inequality uses $d_a\ge 1$. Divide by $T>0$:
\[
1-\frac{i_0-1}{T}\le q\sqrt{\frac{|u|}{T^2}+\frac{v}{T}}.
\]
The left side tends to one, while the right side tends to zero because $q,u,v$ are fixed. This
is impossible. Thus the set of $h_i$ cannot be finite.
\end{proof}

Proposition~\ref{prop:five} and Proposition~\ref{prop:tail} contradict one another under
\eqref{eq:negation}. This supplies a second complete closure of the proof after the two
rational-point finiteness steps. It verifies that the contradiction is not dependent on a
particular four-index selection.

\section{Boundary Conditions and Quantifier Audit}

The two curves are fixed in succession, not simultaneously across all possible input
sequences. To make the quantifier dependence explicit, fix $C$ under the negation of
\eqref{eq:assertion}. The choices have the following dependency order:
\begin{align*}
C&\longmapsto(e_i)_{i\ge 0}\longmapsto(E_i)_{i\ge 0},\\
(E_i)_{i\ge 0}&\longmapsto(i_1,\ldots,i_6,\mu,\nu)\longmapsto f_1,\\
f_1,\ (A_n,d_n)_{n\ge 1}&\longmapsto(\tau,\mathcal{I})\longmapsto B,\\
(B,\tau,(E_i)_{i\ge 0})&\longmapsto(h_i)_{i\ge i_0}.
\end{align*}
If six distinct $h_i$ existed, their fixed indices would determine $f_2$ independently of the
index $n\in\mathcal{I}$. Faltings' theorem could therefore be applied to $f_2$ as a single
curve, contradicting the unboundedness of $d_n$ on $\mathcal{I}$. Otherwise the finite coloring
yields a fixed four-term progression of indices, and only then is one realizing sequence
selected. No exchange of the quantifiers $\forall i$ and $\exists n$ is made: for each finite
set of selected indices, every sufficiently large $n$ in the retained subsequence realizes all
of those indices at once.

Neither of the genus-two applications requires bounds on the height or denominator of the
rational points. In the first, $D_n\in\Q_{>0}$ may vary without bound; the even number of
factors gives the exact square denominator $D_n^6=(D_n^3)^2$. In the second,
$\Lambda\in\Q_{>0}$ need not be a rational square; Lemma~\ref{lem:genus} applies to every
nonzero rational leading coefficient. The six distinct roots, not a restriction on $\Lambda$,
are what give genus two.

The case $C=0$ is also covered by the reconstruction: the alphabet consists solely of $0$, so
$E_i=0$ and the clock has dimension one. Its landing is always zero, but its signed carry
retains the entire nonzero integer. Alternatively the direct four-square theorem gives
$K(0)\le 3$. If zero is excluded from the set of squares in the original question, the result
remains true for that subset. The proof never requires zero to occur in a realizing sequence.

\section{Conclusion of the first-question proof}

The proof yields the quantified assertion
\[
\forall C\in\Z_{\ge 0}\ \exists K(C)\in\Z_{\ge 1}\ \forall d\in\Z_{\ge 1}:\quad
\eqref{eq:sqgap}\implies\ell\le K(C).
\]
The statement is the negation of the existence of one fixed diameter admitting
quasi-progressions of every length. The bound is qualitative: the argument does not specify an
effective value of $K(C)$. The essential arithmetic finiteness is supplied by the two
applications of Faltings' theorem; the quadratic wall, complementary vectors and signed clock
reconstruction are exact algebraic changes of representation. No numerical search, conjectural
uniform bound for rational points, or restriction on the gap parameter is required.

\end{document}